\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs,needspace}
\usepackage[letterpaper,left=.92in,right=.92in,top=.78in,bottom=.78in]{geometry}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Bounded-degree Cutting Planes refutations for tractable finite-domain CSPs},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfkeywords={constraint satisfaction, proof complexity, Cutting Planes, cohomological consistency, weak near-unanimity}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\CP}{\mathrm{CP}}
\newcommand{\CSP}{\operatorname{CSP}}
\newcommand{\Coh}{\mathrm{Coh}}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\lean}[1]{\nolinkurl{#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\title{\bfseries Bounded-degree Cutting Planes refutations\\for tractable finite-domain CSPs}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{\nolinkurl{qianpeng@student.unimelb.edu.au}}.
\href{https://orcid.org/0009-0009-2486-2485}{ORCID 0009-0009-2486-2485}.}\qquad
Peiwei Wu\thanks{\href{https://orcid.org/0009-0008-3096-1669}{ORCID 0009-0008-3096-1669}.}}
\date{5 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \(B\) be a fixed finite relational template whose core admits a weak near-unanimity polymorphism. We prove that every unsatisfiable instance of \(\CSP(B)\) admits a bounded-degree Cutting Planes refutation over the indicators of its direct one-hot encoding, with degree depending only on \(B\) and total binary length polynomial in the input size when every intermediate polynomial is written out in full. Building on the cohomological-width theorem of Peng and Wu, we turn each failed local pin into a modular certificate of polynomial bit length and exclude the corresponding assignment in three Chv\'atal--Gomory divisions from the unpinned premises. The construction and its explicit binary size bound are formalized end-to-end in Lean~4.
\end{abstract}

\section{Introduction and main theorem}
For a fixed finite relational template \(B\), an instance of \(\CSP(B)\) asks whether a finite structure \(I\) admits a homomorphism to \(B\). By the dichotomy conjectured by Feder and Vardi~\cite{fv} and proved by Bulatov and Zhuk~\cite{bulatov,zhuk}, \(\CSP(B)\) lies in \(\mathrm{P}\) if the core of \(B\) admits an idempotent weak near-unanimity (WNU) polymorphism, and is \(\mathrm{NP}\)-complete otherwise. On the tractable side, which proof systems give short refutations of the direct one-hot encoding of every unsatisfiable instance, using only the original indicators?

For every fixed tractable template \(B\), Gaysin~\cite[Theorem~1]{gaysin24} gave a polynomial-time algorithm that takes an unsatisfiable instance \(I\) and produces a proof of the propositional translation of \(\neg\operatorname{HOM}(I,B)\) in the quantified propositional calculus \(G\). This builds on an earlier formalization of Zhuk's algorithm with auxiliary algebraic axioms~\cite{gaysin22}. For Mal'tsev and generalized majority--minority templates, Gaysin obtained polynomial-size extended Frege proofs via \(V^1\)~\cite{gaysin25}.

Templates of bounded width admit constant-width resolution refutations~\cite{bk,ao}. Beyond bounded width, Atserias and Ochremiak~\cite{ao} used linear equations over finite abelian groups to prove lower bounds for bounded-depth Frege. Theorem~18 of their long version gives polynomial-size Lov\'asz--Schrijver refutations of degree~\(6\) for unsatisfiable instances of \(\mathrm{3LIN}(\Z/2\Z)\). For each fixed prime field, Atserias~\cite{atserias15} gave constant-degree, polynomial-size semi-algebraic refutations of inconsistent linear systems with a fixed bound on the number of variables per equation.

Although Lichter and Pago~\cite{lp} showed that \(\Z\)-affine \(k\)-consistency fails at every fixed width on a seven-element Mal'tsev template, \'O~Conghaile's cohomological \(k\)-consistency test \(\Coh_k\)~\cite{oc}---which iteratively pins local assignments and deletes those lacking a compatible family of signed integer tables---decides \(\CSP(B)\) at a template-dependent width \(k_B\) for every finite WNU template~\cite{pw}. Here we convert each failed pin into an explicit three-division derivation excluding that local assignment from premises available prior to the pin, assembling a degree-\(k_B\) Cutting Planes refutation of polynomial total bit length.

Fix a finite relational signature, a template \(B\) on \(q=|B|\) elements, and an input structure \(I\) on \(n=|I|\) vertices. For each \(v\in I\) and \(a\in B\), let \(x_{v,a}\) indicate that \(v\) maps to \(a\). The \emph{direct one-hot encoding} consists of:
\begin{itemize}\setlength{\itemsep}{1.5pt}\setlength{\parskip}{0pt}
  \item the Boolean bounds \(x_{v,a}\ge0\) and \(1-x_{v,a}\ge0\) for every \(v\in I,\; a\in B\);
  \item the at-least-one clause \(\sum_{a\in B}x_{v,a}-1\ge0\) and the pairwise at-most-one clauses \(1-x_{v,a}-x_{v,b}\ge0\) (\(a\neq b\)) for every \(v\in I\);
  \item for every relation occurrence on a set \(W\) of distinct vertices and every assignment \(t\colon W\to B\) violating it (with repeated positions receiving the same value), the forbidden-tuple clause \(|W|-1-\sum_{v\in W}x_{v,t(v)}\ge0\).
\end{itemize}
A violated nullary occurrence contributes the empty clause \(-1 \ge 0\), as does an at-least-one clause when \(q = 0\) and \(n \ge 1\). Let \(F\) denote the deduplicated list of these input inequalities.

We work in degree-\(k\) Cutting Planes \(\CP(k)\)~\cite{bhp}. Lines are integer polynomials \(p \in \Z[\{x_{v,a}\}]\) of total degree at most \(k\), interpreted as \(p \ge 0\) over \(\{0,1\}\)-valued inputs, with no Boolean reduction \(x^2 = x\) required. Starting from \(F\) together with the numerical axioms \(0 \ge 0\) and \(1 \ge 0\) (which follow from the Boolean bounds whenever \(I \times B \neq \varnothing\)), a derivation may apply addition, multiplication by a nonnegative integer, multiplication by an unnegated variable \(x_{v,a}\) whenever \(\deg(p \cdot x_{v,a}) \le k\), and exact Chv\'atal--Gomory division
\[
  \frac{d p + r \ge 0}{p \ge 0} \qquad (d, r \in \N,\; 0 \le r < d).
\]
Earlier lines may be reused by address, forming a directed acyclic proof tape.

\needspace{5\baselineskip}
\begin{theorem}\label{thm:main}
Let \(B\) be a finite relational template admitting a relation-preserving operation \(w\) of arity \(s \ge 2\) such that \(w(a,\ldots,a,b,a,\ldots,a)\) is independent of the position of \(b\). Then there exist a constant \(k_B \ge 1\) and a polynomial \(P_B \in \N[X]\) such that every finite structure \(I \nrightarrow B\) has a \(\CP(k_B)\) refutation of its direct one-hot encoding \(F\) over the variable alphabet \(\{x_{v,a}\}\), ending in \(-1 \ge 0\), whose complete binary encoding---including all instructions, back-references, divisors, and fully expanded intermediate polynomials---has length at most \(P_B(n + |F|)\).
\end{theorem}

The hypothesis holds whenever the core \(C\) of \(B\) admits an idempotent WNU polymorphism \(w_C\): given a retraction \(r\colon B\to C\) and inclusion \(\iota\colon C\hookrightarrow B\), the operation \((a_1,\ldots,a_s)\mapsto\iota(w_C(r(a_1),\ldots,r(a_s)))\) preserves every relation of \(B\) and satisfies the required identities, so the refutation operates directly on the indicators for \(B\).

\section{Lattice formulation of cohomological consistency}
Fix \(k \ge 1\) at least the maximum relation arity of the signature. A \emph{cell} is a pair \(j = (U,t)\) consisting of a vertex context \(U \subseteq I\) with \(|U| \le k\) and an assignment \(t \colon U \to B\). Associated to \(j\) is the degree-\(|U|\) monomial
\[
  y_{U,t} = \prod_{v \in U} x_{v,t(v)},
\]
with \(y_{\varnothing,()} = 1\) for the empty cell. A cell \((U,t)\) is \emph{legal} if \(t\) satisfies every relation occurrence whose vertex set lies in \(U\).

To separate linear algebra from propositional derivations, introduce independent integer coordinates \(z_{U,t}\) indexed by all cells. Given a set \(S\) of surviving cells, let \(H_S z = 0\) denote the homogeneous integer system consisting of the support equations \(z_j = 0\) for all \(j \notin S\) and the one-step cover equations
\begin{equation}\label{eq:cover}
  z_{U,t} - \sum_{a \in B} z_{U \cup \{v\},\, t \cup (v,a)} = 0 \qquad (v \notin U,\; |U| < k).
\end{equation}
To test a surviving cell \(c=(U,s)\) for a \emph{full pin}, append the equations \(z_{U,t}=[t=s]\) for all \(t\colon U\to B\), fixing the \(U\)-block to the point mass \(\delta_s\) (prescribing only \(z_{U,s}=1\) would allow other nonzero entries in the block to cancel).

\needspace{5\baselineskip}
\begin{lemma}\label{lem:fixed}
Every integral solution \(z\) to the system \(H_S z = 0\) pinned at \((U,s)\) defines a compatible family of integer tables supported on \(S\) and pinned at \(\delta_s\) in the sense of \'O~Conghaile~\cite[Definition~4]{oc}. Consequently, if a nonempty set \(S\) consists solely of legal cells and every \(c \in S\) admits an integral pinned solution, then \(S\) lies inside the greatest surviving family of \(\Coh_k\).
\end{lemma}
\begin{proof}
Viewing each \(U\)-block as an integer-valued function supported on \(S(U)\), induction on \(|W \setminus V|\) composes~\eqref{eq:cover} into full marginalization \(z_{V,t} = \sum_{w|_V = t} z_{W,w}\) for every \(V \subseteq W\) with \(|W| \le k\). In particular, marginalizing the pin \(z_{U,\cdot} = \delta_s\) down to \(\varnothing\) yields \(z_{\varnothing,()} = 1\) and hence total mass \(1\) on every block.

For any \(s \in S(U)\) and \(V \subseteq U\), marginalizing its witness \(z\) to \(V\) gives \(\delta_{s|_V}\), so \(s|_V \in S(V)\) (and is legal) with the same witness. For every \(v \notin V\) with \(|V \cup \{v\}| \le k\), the entries of \(z\) over extensions of \(s|_V\) in \(V \cup \{v\}\) sum to \(1\), guaranteeing at least one surviving extension in \(S(V \cup \{v\})\). Thus \(S\) is postfixed under the deletion operator of~\cite[Definition~4]{oc} and therefore contained in its greatest fixed point.
\end{proof}

By~\cite[Theorem~1.1]{pw}, every template \(B\) satisfying the hypothesis of Theorem~\ref{thm:main} has a constant width \(k_B\) (at least the maximum relation arity) such that the greatest surviving family of \(\Coh_{k_B}\) is nonempty if and only if \(I \to B\). Hence, whenever \(I \nrightarrow B\), starting from all \(M\) cells and repeatedly deleting an illegal cell or a cell whose full pin is integrally infeasible must eliminate \((\varnothing,())\) in at most \(M\) steps.

\section{Modular certificates for infeasible integer systems}
A linear system such as \(z_1+z_2=1,\; z_1-z_2=0\) is rationally consistent yet integrally infeasible, certified by adding the two equations to obtain \(2z_1=1\) and reducing modulo \(2\). The following lemma supplies a modular certificate of explicitly bounded bit length for any \(\{-1,0,1\}\)-system.

\begin{lemma}\label{lem:mod}
Let \(E \in \{-1,0,1\}^{h \times m}\) and \(b \in \{-1,0,1\}^h\). If \(Ez = b\) has no solution \(z \in \Z^m\), then there exist an integer \(d\) with \(2 \le d \le 2^{(h+m+3)^2} + 1\) and a vector \(w \in \{0,\ldots,d-1\}^h\) such that \(w^\top E \equiv 0 \pmod d\) and \(w^\top b \not\equiv 0 \pmod d\).
\end{lemma}
\begin{proof}
We first clear denominators in any rationally consistent system \(Ax = f\), where \(A \in \{-1,0,1\}^{u \times v}\) and \(f \in \Z^u\), with a multiplier independent of \(f\). Choose \(s \le \min(u,v)\) linearly independent rows spanning the row space of \(A\) to form \(C \in \{-1,0,1\}^{s \times v}\), and let \(f_C\) be the corresponding restriction of \(f\). The integer Gram matrix \(G = CC^\top\) is positive definite, hence nonsingular (including \(s=0\) with \(\det G = 1\)). Setting
\[
  z = \operatorname{sgn}(\det G)\, C^\top \operatorname{adj}(G) f_C, \qquad D = |\det G| \ge 1,
\]
we have \(Cz = D f_C\). Since \(Ax = f\) is rationally consistent, every remaining row of \(A\) is a rational linear combination of the rows of \(C\) with the same combination of right-hand sides, so \(Az = Df\). Because every entry of \(G\) has absolute value at most \(v\), the Leibniz expansion gives
\[
  D \le s!\, v^s \le (sv)^s \le 2^{(u+v+2)^2}.
\]

Now suppose \(b \notin E\Z^m\). In the finitely generated abelian group \(\Z^h/E\Z^m\), choose a cyclic summand on which the image of \(b\) is nonzero. A finite cyclic summand embeds into \(\Q/\Z\), while on an infinite cyclic summand where the component of \(b\) is \(t\neq 0\) we send the generator to \(1/(|t|+1) \bmod \Z\). Composing with the quotient map yields a character nonzero on \(b\); lifting the images of the standard basis of \(\Z^h\) gives \(\ell \in \Q^h\) with \(E^\top \ell = v_0 \in \Z^m\) and \(\ell^\top b \notin \Z\). Clearing denominators in \(E^\top \ell = v_0\) (with \(u=m\), \(v=h\)) produces \(w \in \Z^h\) and \(1 \le D \le 2^{(h+m+2)^2}\) satisfying \(E^\top w = D v_0\). If \(D \nmid w^\top b\), then necessarily \(D \ge 2\), and reducing \(w\) modulo \(d = D\) gives the required certificate.

If instead \(D \mid w^\top b\), then \(u_0 = \ell - w/D \in \Q^h\) satisfies \(E^\top u_0 = 0\) and \(u_0^\top b \neq 0\). Rescaling \(u_0\) gives a rational solution to the augmented system \(E^\top u = 0,\; b^\top u = 1\), which has \(m+1\) rows, \(h\) columns, and entries in \(\{-1,0,1\}\). Clearing denominators once more produces \(w' \in \Z^h\) and \(1 \le D' \le 2^{(h+m+3)^2}\) such that \(E^\top w' = 0\) and \(b^\top w' = D'\). Setting \(d = D' + 1\) gives \(2 \le d \le 2^{(h+m+3)^2} + 1\), and taking \(w \in \{0,\ldots,d-1\}^h\) to be the coordinatewise reduction of \(w'\) modulo \(d\) yields \(w^\top E \equiv 0 \pmod d\) and \(w^\top b \equiv D' \equiv -1 \not\equiv 0 \pmod d\).
\end{proof}

\section{Excluding a failed pin in three divisions}
In nonnegative cell coordinates the full pin is the face \(y_s=1\) of the block simplex. In analogy with the face-lifting lemma for Cutting Planes~\cite[Lemma~2]{cct}, the modular certificate of Lemma~\ref{lem:mod} yields an explicit three-division derivation of \(-y_s\ge0\) from the unpinned premises.

\begin{lemma}\label{lem:cut}
Suppose the full pin at \(s\) in a block \(J\) fails integrally for \(H_S z = 0\). From the unconditional inequalities \(\pm H_S y \ge 0\), \(y_j \ge 0\) (\(j \in J\)), \(1 - y_s \ge 0\), and \(1 - \sum_{j \in J} y_j \ge 0\), three division steps and ordinary \(\CP\) additions and scalings derive \(-y_s \ge 0\).
\end{lemma}
\begin{proof}
Let \((d,w)\) be the certificate of Lemma~\ref{lem:mod} for the pinned system, where \(b\) has a single \(1\) at the pin row for \(s\) and \(0\) elsewhere. Split \(w\) into multipliers \(\lambda\) on the rows of \(H_S\) and multipliers \(\mu_j \in \{0,\ldots,d-1\}\) on the block equations \(z_j = [j=s]\). Then \(w^\top b = \mu_s\), so \(w^\top b \not\equiv 0 \pmod d\) gives \(0 < \mu_s < d\). Because every entry of \(w^\top E\) is divisible by \(d\), dividing each column coefficient by \(d\) and substituting the cell monomials \(y_c\) yields an integer polynomial \(P\) satisfying the formal identity
\[
  dP = H + \sum_{j \in J} \mu_j y_j, \qquad H = \lambda^\top H_S y.
\]
Both \(H \ge 0\) and \(-H \ge 0\) follow by scaling the rows of \(\pm H_S y \ge 0\) by the nonnegative integers \(\lambda_i\). In the following two identities the right-hand sides are nonnegative integer combinations of the available premises:
\begin{align*}
  d(P - y_s) + (d - \mu_s)
    &= H + \sum_{j \neq s} \mu_j y_j + (d - \mu_s)(1 - y_s),\\
  d(1 - y_s - P) + \mu_s
    &= -H + d\Bigl(1 - \sum_{j \in J} y_j\Bigr)
       + \sum_{j \neq s} (d - \mu_j) y_j + \mu_s (1 - y_s).
\end{align*}
Since \(0 < \mu_s < d\), both remainders \(d - \mu_s\) and \(\mu_s\) lie in \(\{1,\ldots,d-1\}\). Dividing each line by \(d\) yields \(P - y_s \ge 0\) and \(1 - y_s - P \ge 0\). Adding them gives \(1 - 2 y_s = 2(-y_s) + 1 \ge 0\), and dividing by \(2\) yields \(-y_s \ge 0\).
\end{proof}

Geometrically, setting \(y_s=1\) forces \(y_j=0\) for \(j\neq s\) by the block upper bound and nonnegativity; with \(H=0\), the unrounded identity then forces \(P=\mu_s/d \in (0,1)\), contradicting integrality of \(P\). For the empty cell \(y_{\varnothing,()}=1\), excluding it produces the final contradiction \(-1\ge0\).

\section{Local derivations and proof of Theorem~\ref{thm:main}}
\begin{lemma}\label{lem:local}
From the direct encoding \(F\), \(\CP(k)\) derives both orientations of every cover equation~\eqref{eq:cover}, both orientations of every block simplex \(\sum_{t: U \to B} y_{U,t} = 1\), the bounds \(0 \le y_{U,t} \le 1\), and the exclusion \(-y_{U,t} \ge 0\) for every illegal cell \((U,t)\). For fixed \(q\) and \(k\), each derivation has primitive instruction cost bounded by a constant depending only on \(q\) and \(k\).
\end{lemma}
\begin{proof}
Fix \(v \in I\). The at-least-one premise is \(\sum_{a \in B} x_{v,a} - 1 \ge 0\). For \(1 - \sum_{a \in T} x_{v,a} \ge 0\) we induct on \(h=|T|\), with \(h=0\) and \(h=1\) given by \(1\ge0\) and the Boolean upper bound. Given the bound on a nonempty set \(T\) of size \(h\) and \(a \notin T\), adding \(h - 1\) times the induction hypothesis to the \(h\) pairwise clauses \(1 - x_{v,b} - x_{v,a} \ge 0\) (\(b \in T\)) gives
\[
  h\Bigl(1 - \sum_{b \in T \cup \{a\}} x_{v,b}\Bigr) + (h - 1) \ge 0,
\]
and dividing by \(h\) completes the induction (when \(q = 0\), the two orientations are simply \(-1 \ge 0\) and \(1 \ge 0\)).

Multiplying both orientations of \(\sum_{a \in B} x_{v,a} = 1\) by the positive literals of a parent assignment \(t \colon U \to B\) (\(|U| < k\), \(v \notin U\)) produces both orientations of~\eqref{eq:cover} at degree \(|U| + 1 \le k\). Summing~\eqref{eq:cover} over all \(t \colon U \to B\) extends the block simplex from \(U\) to \(U \cup \{v\}\); starting from \(y_{\varnothing,()} = 1\) yields both orientations of every block simplex.

Repeated multiplication of \(1 \ge 0\) by positive literals yields \(y_{U,t} \ge 0\). For any product \(m = \prod_{r=1}^{\ell} z_r\) of variables in \(F\) (\(\ell \le k\)), the telescoping identity \(1 - m = \sum_{r=1}^{\ell} (1 - z_r) \prod_{i < r} z_i\) derives \(1 - m \ge 0\) from the Boolean upper bounds, and multiplying \(1 - \prod_{r \neq i} z_r \ge 0\) by \(z_i\) gives \(z_i - m \ge 0\). Finally, if \((U,t)\) violates an occurrence on \(W \subseteq U\), write \(h = |W|\) and \(m = y_{U,t}\). If \(h = 0\), adding \(1 - m \ge 0\) to the empty input clause \(-1 \ge 0\) gives \(-m \ge 0\); if \(h > 0\), adding the \(h\) inequalities \(x_{v,t(v)} - m \ge 0\) (\(v \in W\)) to the forbidden-tuple clause \(h - 1 - \sum_{v \in W} x_{v,t(v)} \ge 0\) gives \(h(-m) + (h - 1) \ge 0\), and dividing by \(h\) yields \(-m \ge 0\). Each derivation involves at most \(k\) vertices and at most \((q+1)^k\) block assignments.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix \(I\nrightarrow B\), let \(k = k_B\) be the completeness width from~\cite{pw}, and write \(M\) for the number of cells of size at most \(k\). By Lemma~\ref{lem:local}, we first derive and save the cover equations~\eqref{eq:cover}, block simplices, and cell bounds \(0 \le y_c \le 1\). As long as \((\varnothing,())\) remains in the surviving set \(S\), Lemma~\ref{lem:fixed} guarantees either an illegal cell in \(S\) (excluded by Lemma~\ref{lem:local}) or a cell in \(S\) whose full pin fails integrally (excluded by Lemma~\ref{lem:cut}). Pairing each derived \(-y_j \ge 0\) with \(y_j \ge 0\) supplies both orientations of \(y_j = 0\) for the next support system. After at most \(M\) deletions, \((\varnothing,())\) is excluded, producing \(-1 \ge 0\).

There are at most \(M\le(n+1)^k(q+1)^k\) cells, and each pinned system has at most \(M(n+1)\) unpinned rows and \((q+1)^k\) pin rows with entries in \(\{-1,0,1\}\). Lemma~\ref{lem:mod} therefore bounds the bit lengths of the modulus and all multipliers by a polynomial in \(n\) for fixed \(q,k\). Put \(\ell(d)=1+\lfloor\log_2(\max\{1,d\})\rfloor\). Assigning cost \(1\) to input, constant, addition, and literal-multiplication steps, \(\ell(d)+1\) to scaling by \(d\), and \(2(\ell(d)+1)\) to division by \(d\), each deletion combines polynomially many rows of polynomial cost; hence the total instruction cost \(b\) and line count are polynomial in \(n\).

Every line has degree at most \(k\) in \(nq\) variables, hence at most \((nq+1)^k\) monomials. Input coefficients have magnitude at most \(k\); addition at most doubles the maximum magnitude; literal multiplication preserves it; scaling by \(d>0\) adds at most \(\ell(d)\) bits; and exact division \(g = dp + r \mapsto p\) (\(0 \le r < d\)) never increases any coefficient magnitude (for the constant term, \(|c_0(g)| = d|c_0(p)| - r \ge |c_0(p)|\) whenever \(c_0(p) \le -1\), and \(c_0(g) \ge c_0(p)\) when \(c_0(p) \ge 0\)). Every coefficient on the tape therefore has magnitude at most \(2^{2k+q+5+b}\), of polynomial bit length in \(n\). Printing all instructions, back-references, divisors, monomial indices, and signed binary coefficients thus takes at most \(P_B(n + |F|)\) bits for a polynomial \(P_B \in \N[X]\) depending only on \(q\) and \(k\).
\end{proof}

\section{Formal verification, examples, and open questions}\label{sec:lean}
The Lean~4.35.0 theorem \lean{CohProof.wnu_onehot_bit_refutations} uses \lean{Question13.Relational.question13}~\cite{pw} to prove that every \(I\nrightarrow B\) admits a checked \(\CP(k_B)\) refutation over \(I\times B\). For \(k=k_B\) and \(N=n+|F|\), \lean{bitPolynomial} bounds its expanded binary length by \(O_{q,k}((N+1)^{9k+6})\). The instruction budget contributes degree at most \(4k+3\) for each of the line count and coefficient bit length, and the monomial count per line contributes at most \(k\).

Valid instructions determine their conclusions uniquely (\lean{CohProof.Valid.unique}), and checked proofs are sound on Boolean inputs (\lean{CohProof.Checked.sound}). The encoding \(F\) has a Boolean model if and only if \(I\to B\) (\lean{CohProof.onehot_models_iff_hom}). Both the Lean kernel and the independent Rust checker \emph{nanoda} accepted the export, including the \(98\)-line triangle replay (\lean{CohProof.TriangleReplay.replay}). The seven named declarations and their dependencies total 41,302 declarations and use only \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}.

The Lean proof uses classical choice. For fixed \(q\) and \(k\ge1\) with \(k\) at least the maximum relation arity, a deterministic polynomial-time algorithm produces a \(\CP(k)\) refutation whenever \(\Coh_k\) rejects. Each round tests polynomially many pins by Smith normal form with unimodular transformations~\cite{kb}. A failed divisibility test supplies a separating modulus. For a zero row with nonzero transformed right-hand side \(t\), take \(d=|t|+1\). At a deciding width \(k_B\), this covers every unsatisfiable instance of \(B\).

For example, \(\Coh_2\) accepts the Boolean \(2\)-SAT instance given by the two implication chains
\[
  x\Rightarrow y\Rightarrow z\Rightarrow\neg x,\qquad
  \neg x\Rightarrow u\Rightarrow v\Rightarrow x.
\]
Both values of \(x\) yield a contradiction, and Boolean majority preserves every clause relation. For a legal width-\(2\) pin, choose singleton point masses agreeing with the pin on its scope and keep the prescribed point mass on its block. On each constrained pair, the three allowed pairs form a tree on two copies of \(\{0,1\}\). Eliminating leaves realizes any integer row and column marginals of equal total by a signed table. For unconstrained pairs, take the product of the marginals. All \(1+10+40-6=45\) legal cells survive. At width \(3\) the same CNF yields a checked \(141\)-line refutation.

\begin{table}[ht]
\centering
\caption{Refutations replayed from the direct one-hot CNF and compiler instructions. Max.\ \(|c|\) includes constant terms; support counts nonconstant monomials.}\label{tab:tests}
\smallskip
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Instance & Degree & Lines & Max.\ \(|c|\) & Max.\ support & Pin moduli\\
\midrule
Triangle (\(K_3 \nrightarrow K_2\)) & 2 & 98 & 2 & 11 & 2\\
Odd-charged \(K_4\) parity system & 3 & 540 & 3 & 47 & 2\\
Two-orbit selector (mixed moduli) & 2 & 842 & 7 & 60 & 2, 3\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:tests} gives three further replays. The \(K_4\) parity system has Boolean edge variables and vertex constraints of odd total charge. In the selector, a Boolean variable chooses an orbit of \((0\,1)(2\,3\,4)\). Three five-valued variables form a cycle with two equalities and one application of the permutation. A cut modulo \(3\) reuses a deletion modulo \(2\). As controls, the compiler accepted the four-cycle \(C_4\to K_2\), and the checker rejected the selector proof after one divisor was altered.

The supplementary script \mbox{\lean{replay_width_example.py}} reproduces the five-variable example, and the Zenodo archive contains the Lean sources, proof export, DIMACS inputs, traces, and replay scripts for Table~\ref{tab:tests} (\doi{10.5281/zenodo.24853257}).

With auxiliary cell variables \(y_{U,t}\), the deletion step admits a purely linear Cutting Planes formulation: starting from \(F\), impose \(0\le y_{U,t}\le1\), \(y_{\varnothing,()}=1\), \(y_{\{v\},a}=x_{v,a}\), and both orientations of~\eqref{eq:cover}. Summing~\eqref{eq:cover} gives the block simplices, marginalization and nonnegativity give \(y_{U,t}\le x_{v,t(v)}\) (\(v\in U\)), illegal cells are excluded in at most one rounding step as in Lemma~\ref{lem:local}, and each simultaneous round of failed pins increases the Chv\'atal--Gomory rank by at most two (the two divisions by \(d\) use only premises from before the round, and the division by \(2\) combines their conclusions).

On the original indicators, however, even a degree-\(2\) monomial \(xy\) is not affine on \(\{0,1\}^2\), so substituting \(y_{U,t}\) raises degree. Although specific instances such as \(2\)-coloring of the odd \(9\)-cycle (\(C_9 \nrightarrow K_2\)) admit short linear Cutting Planes refutations (68 lines in the replay package), whether linear Cutting Planes admits polynomial-bit-size refutations on the direct one-hot encoding for every fixed WNU template---and what the least sufficient degree is for a given template---remain open.

\needspace{5\baselineskip}
\section*{Author contributions and use of AI}
Building on their cohomological-width theorem~\cite{pw}, Qian Peng and Peiwei Wu discussed proof strategies and guided OpenAI Codex when progress stalled. Codex assisted with the proof, its Lean~4 formalization, the example checker, and the manuscript draft, which the authors revised with Google Gemini. Both authors take full responsibility for the mathematical content of the paper.

\needspace{12\baselineskip}

\end{document}